\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.02in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Small prime summands in binary Goldbach representations},pdfauthor={Wren Aquila}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Pe}{\mathbb P_{\rm e}}
\newcommand{\Ee}{\mathbb E_{\rm e}}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\ind}{\mathbf 1}
\newcommand{\PP}{\mathcal P}
\newcommand{\TV}{d_{\rm TV}}
\newcommand{\MP}{\operatorname{MP}}
\newcommand{\e}{\mathrm e}
\newcommand{\norm}[1]{\left\|#1\right\|_2}
\newcommand{\eps}{\varepsilon}
\title{Small prime summands in binary Goldbach representations}
\author{Wren Aquila}
\date{14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix \(c>0\) and an integer \(r\ge0\). A positive proportion of even
integers \(N\in(X,2X]\) have exactly \(r\) Goldbach representations using
a prime at most \(c\log X\log\log X\). In particular, the lower density
having none is at least \(\tfrac13e^{-3c}+\tfrac23e^{-3c/2}\).
These assertions are unconditional. We compare the factorial moments
with those of a mixed Poisson distribution whose intensity is determined
by ordinary primes in the interval below \(N\). The resulting lower
bound involving the full Goldbach singular series is attained precisely
when primes in intervals of this length obey the mean-square prime
number theorem in each fixed squarefree progression. Above this length
the same condition characterizes the mean-square asymptotic for the
number of representations. At every polynomial length \(X^\theta\)
with \(\theta>1/15\), the lower bound has an exceptional set of size
\(O_A(X/\log^A X)\) for each \(A>0\). This gives the same exponent
for Melnyk's least covering vertex. A fixed odd prime, including 3,
covers a positive proportion via a polylogarithmic Goldbach summand.
On every sufficiently large even row, a Walsh estimate of Bourgain and
Chen's theorem give a prime vertex for a prime-plus-almost-prime pair.
This proves the asymptotic case of Melnyk's Question~6.
\end{abstract}

\section{The least summand}

Let \(X\) range over positive even integers, let \(N\) be uniform on the
integers in \((X,2X]\), and write \(L=\log X\). The symbols \(\Ee,\Pe\)
condition this choice on \(N\) even. Write \(\PP\) for the odd primes.
For an integer \(H\to\infty\) with \(H\le X^{1-\delta}\), where
\(\delta>0\) is fixed, put
\[
 P=\#\{p\in\PP:p\le H\},\quad \alpha=P/L,\qquad
 Z(N)=\#\{p\in\PP:p\le H,\ N-p\in\PP\}.
\]
Eventually \(H<N/2\), so these are distinct unordered representations.
The least summand \(g(N)\) is the least prime in a Goldbach
representation, with value \(+\infty\) if none exists. For even \(N>4\)
the event \(g(N)>H\) is exactly \(Z(N)=0\).
The critical range \(\alpha\to c\in(0,\infty)\) includes
\(H=\lfloor c\log X\log\log X\rfloor\), by the prime number theorem.

For even \(n\), let
\[
 \Sg(n)=2C_2\prod_{\substack{p\mid n\\p>2}}\frac{p-1}{p-2},
 \qquad C_2=\prod_{p>2}\left(1-\frac1{(p-1)^2}\right),
\]
and set \(\Sg(n)=0\) for odd \(n\). Let \(U\) be a uniform even
profinite integer: its residues modulo fixed even integers have the
consistent uniform laws on even classes. In particular its residues
at odd primes are independent and uniform. Define \(\Sg(U)\) by the
same product. Its
convergence in every fixed moment is proved below. In particular
\(\E\Sg(U)=2\).

\begin{theorem}\label{counts}
Suppose \(P/\log X\to c\in(0,\infty)\). Unconditionally, for each
fixed integer \(r\ge0\),
\[
 \liminf_{X\to\infty}\Pe\{Z(N)=r\}>0.
\]
For the least summand one has
\begin{equation}\label{void}
 \liminf_{X\to\infty}\Pe\{g(N)>H\}
 \ \ge\ \E e^{-c\Sg(U)}
 \ \ge\ \tfrac13e^{-3c}+\tfrac23e^{-3c/2}.
\end{equation}
The same lower bound holds with \(H<g(N)<\infty\).
On every fixed even class \(a\bmod V\) with \(V\) even, the positive
lower proportion for each \(r\) persists, and the full void lower bound
is \(\E[e^{-c\Sg(U)}\mid U\equiv a\bmod V]\).
\end{theorem}

The final assertion uses the classical density-one Goldbach theorem
\cite[Chapter~3]{vaughan}. Thus each fixed multiple of the scale misses
a positive proportion of even integers which do have Goldbach
representations.

For fixed squarefree \(m\ge1\) and a reduced class \(b\bmod m\), define
\[
 T_{m,b}(N)=\frac{L}{H}
 \#\{p\in\PP:N-H\le p<N,\ p\equiv b\bmod m\}.
\]
Consider the ordinary short-interval prime-counting assertion
\begin{equation*}\tag{P}\label{pnt}
 \E\left|T_{m,b}(N)-1/\phi(m)\right|^2\longrightarrow 0
 \qquad\text{for every fixed squarefree \(m\) and every such \(b\)} .
\end{equation*}
The average in \eqref{pnt} runs over all integer endpoints. Each modulus
is fixed before \(X\) tends to infinity. For \(m=1\) there is one class.

\begin{theorem}\label{equiv}
Assume \(P/\log X\to c\in(0,\infty)\). The following assertions are
equivalent.
\begin{enumerate}
\item The short-interval prime counts satisfy \eqref{pnt}.
\item For every integer \(r\ge0\),
\[
  \Pe\{Z(N)=r\}\ \longrightarrow\
  \E\!\left[e^{-c\Sg(U)}\frac{(c\Sg(U))^r}{r!}\right].
\]
\item The proportion \(\Pe\{g(N)>H\}\) tends to \(\E e^{-c\Sg(U)}\).
\end{enumerate}
If \(P/\log X\to\infty\), then \eqref{pnt} is equivalent to
\begin{equation}\label{hl}
             \Ee\left|Z(N)/\alpha-\Sg(N)\right|^2\longrightarrow0 .
\end{equation}
These equivalences are unconditional. Assertion \eqref{pnt} at the
critical length is a hypothesis when used to identify the limiting law.
\end{theorem}

\begin{corollary}\label{concrete}
Let \(H\le X^{1-\delta}\) with fixed \(\delta>0\).
\begin{enumerate}
\item Unconditionally, for \(H\ge X^{1/15+\eps}\), \(\eps>0\) fixed,
there is \(c_\eps>0\) such that \(Z(N)\ge c_\eps P/\log X\) for
almost every even \(N\in(X,2X]\). For \(H\ge X^{1/6+\eps}\) the
mean-square asymptotic \eqref{hl} holds unconditionally.
\item Assume GRH for Dirichlet \(L\)-functions. If
\(H/(\log X)^2\to\infty\), then \eqref{hl} holds. In particular almost
every even \(N\in(X,2X]\) has \(g(N)\le H\).
\end{enumerate}
\end{corollary}

The polynomial ranges follow from Koukoulopoulos's short-interval
estimates \cite[Theorems~1.1 and 1.3]{short}. The GRH application uses
Prachar's mean square in the form \cite[(2)]{gmp}. The unconditional
arguments use Siegel--Walfisz and their thresholds can be ineffective.
They require no hypothesis on real zeros. The assumption in part 2 is
the Dirichlet GRH for which L.~Alp\"oge has announced a proof formalised
in Lean \cite{alp}.

\paragraph{Earlier work.}
Granville, van de Lune and te Riele \cite{gran} studied minimal Goldbach partitions.
Oliveira e Silva, Herzog and Pardi computed their frequencies and
compared predictions from the Hardy--Littlewood tuple conjecture with
their data \cite[\S\S1--2]{ohp}. Juh\'asz and Bartalos \cite{jb}
investigated empirical rankings of minimal summands for unequal linear
coefficients. Prachar \cite{prachar} and Wolke and Zhan \cite{wz} studied a small
first summand. The latter give the exponent \(1/3+\eps\) for almost
all totals. Under Dirichlet GRH, Dufner \cite{duf} obtained an
asymptotic with a power-logarithmic exceptional-set saving at
\(H=(\log X)^C\), for \(C>44+5A\) and saving \((\log X)^{-A}\).
Under the same hypothesis, Corollary~\ref{concrete}(2) gives
mean-square convergence at every \(H/(\log X)^2\to\infty\).
Independently, Lin \cite[Theorem~1]{lin} proves under Dirichlet GRH the
Hardy--Littlewood asymptotic for representations with \(p\le M\) on one
set of almost all even \(N\in[X,2X]\), simultaneously for
\(M_0\le M\le X\), whenever \(M_0/((\log X)^2(\log\log X)^4)\to\infty\).
Under the same hypothesis, for fixed \(C>4\) and
\((\log X)^2(\log\log X)^C\le M\le X\), at most
\(O_C(X(\log X)(\log 2M)^2M^{-1/2})\) even \(N\in[X,2X]\) lack such a
representation. Unconditionally Lin obtains the almost-all asymptotic
for each \(M\) with \(X^{2/15+\eps}\le M\le X\), \(\eps>0\) fixed
\cite[Theorem~3]{lin}. Dufner and Wolke
\cite{dw} showed, by a combinatorial argument, the existence of thin
subsets of primes supplying a summand for almost all even integers. The location of the summand is prescribed
here. Gallagher's factorial-moment method and his average of singular
series \cite{gallagher} give a Poisson law for ordinary primes in
intervals of length \(c\log X\) under a uniform prime-tuples hypothesis.
Kowalski \cite{kow} developed the corresponding averages for polynomial
families. We use cancellation among the small summands before estimating
large-prime tuples. An upper sieve then suffices for all distinct shifts
at the large scale.
By a union bound, Shi \cite[Theorem~6.22]{shi} shows that
\(g(N)>\psi(N)\log N\log\log N\) for almost all even \(N\) whenever
\(\psi(N)\to0\), and that
\(\max_{4\le N\le X,\ 2\mid N}g(N)\ge(1/2+o(1))\log X\log\log X\).
By Theorem~\ref{counts}, for each fixed \(c>0\), a positive lower
proportion of even \(N\in(X,2X]\) have \(g(N)>c\log X\log\log X\).
In particular
\(\max_{4\le N\le X,\ 2\mid N}g(N)/(\log X\log\log X)\to\infty\), so
the constant \(1/2\) can be replaced by any constant.
Independently, Shaik \cite{shaik} shows on every block
\((X,X+X^{3/4}]\) that at \(h=\lfloor c\log X\log\log X\rfloor\) a
positive lower proportion of the even integers have a representation
with \(p\le h\) for each fixed \(c>0\), and that a positive lower
proportion have none when \(0<c<1/(2C_2)\). Shaik also proves the
Hardy--Littlewood asymptotic for almost all even integers in such blocks
when \(p\le X^\eta\), \(0.37<\eta<1\) (\(0.37<\eta<3/4\) in his
version~1.0).
Under Dirichlet GRH, Shaik obtains the mean-square asymptotic on every
block \((X,X+Y]\) with \(X^\kappa\le Y\le X\), \(\kappa>0\) fixed, for
integer cutoffs \(h\) with \(h(\log X)^2=o(Y)\) and
\(X(\log X)^2/(Yh)\to0\). For \(Y=X\) this includes the range of
Corollary~\ref{concrete}(2). Unconditionally he obtains the almost-all
asymptotic for \(h=\lfloor X^\eta\rfloor\), \(2/15<\eta<1\), on every
block with \(X/\omega_\eta(X)\le Y\le X\), for some function
\(\omega_\eta(X)\to\infty\).
Karalis and Cleveland \cite[Propositions~3X and 3Y]{kc} show without
hypothesis that, for fixed \(c_0>0\), \(D>1\) and \(m\ge1\), there is
\(c>0\) such that, for all large \(X\), whenever
\(X^{21/40}\le Y\le X\) and \(c_0\log X\log\log X\le h\le(\log X)^D\),
at least \(cY\) even integers \(N\in[X,X+Y]\) have at least \(m\)
representations \(N=p+q\) and at least \(m\) representations
\(N=q-p\) with primes \(p\le h\). They also show that almost none of
the even integers of such an interval has a representation of either
kind with \(p\le h\) when \(h=o(\log X\log\log X)\).
Under Dirichlet GRH, for \((\log 3X)^2\le h\le\sqrt X\), they bound
the mean square over even \(N\in(X,2X]\) of the deviation of the
number of representations \(N=p+q\) with \(p\le h\), weighted by
\(\log p\log q\), from \(h\Sg(N)\) by \(O(h^2/\log(2+\min\{h/(\log 3X)^2,\log h\}))\), and
likewise for \(N=q-p\) \cite[Proposition~3U]{kc}.

Melnyk \cite[Propositions~10--11]{mel} obtains \(g(N)\le N^\theta\)
for every \(\theta>8/33\), with arbitrary logarithmic saving in the
exceptional set, using the averaged prime-pair theorem of
Matom\"aki, Radziwi\l{}\l{} and Tao \cite[Theorem~1.3(i)]{mrt}. His covering-prime estimate
uses every exponent \(>10/33\). Proposition~\ref{quant} below gives the
same type of saving for \(g(N)\) when \(\theta>1/15\).
Karalis and Cleveland \cite[Propositions~3T, 3V and 3W]{kc} prove
without hypothesis that, for \(1/15<\theta<1\), all even
\(N\in(X,2X]\) outside \(O_\theta(X/\log\log X)\) exceptions have a
weighted number of representations \(N=p+q\) with \(p\le X^\theta\)
that is at least a positive constant times its expected value, and
likewise for \(N=q-p\). For \(1/6<\theta<1\) and \(0<\vartheta\le1\)
they show that both weighted numbers with \(p\le N^\theta\) lie within
a factor \(1\pm\vartheta\) of their expected value for all even
\(N\le X\) outside \(O_\theta(\vartheta^{-3}X/\log\log X)\) exceptions.
They also show that, when \(H\le X/2\) and
\(H/(\log X\log\log X)\to\infty\), the Hardy--Littlewood asymptotic for
the representations with \(p\le H\) holds in mean absolute deviation
over even \(N\in(X,2X]\) if and only if the primes in intervals of length
\(H\) obey the prime number theorem in the same sense in each reduced
class to each fixed squarefree modulus. For the sums \(p+q\),
Proposition~\ref{quant} has the same exponent \(1/15\), from the same
work of Koukoulopoulos \cite{short}, with an exceptional set of size
\(O_{\theta,A}(X(\log X)^{-A})\) for each \(A>0\).
Corollary~\ref{concrete}(1) gives the mean-square asymptotic
\eqref{hl} for \(H\ge X^{1/6+\eps}\), with no rate of convergence, and
Theorem~\ref{equiv} states the corresponding equivalence in mean square.
Theorem~\ref{cover} answers the sub-\(8/33\) clause of Melnyk's Question 5.
Under Dirichlet GRH, Theorem~\ref{cover} gives a polylogarithmic
covering vertex on a density-one set, and Proposition~\ref{quant}
gives a power saving for the number of exceptions to \(g(N)\le N^\theta\)
for every fixed \(0<\theta<1\). This latter conclusion holds for
every \(1/6<\theta<1\), in particular below \(1/2\) as Question~5
asks, if every nontrivial zero of zeta and of every primitive
Dirichlet \(L\)-function, real zeros included, has real part at most
\(7/8\). Lin's GRH bound quoted above \cite[Theorem~1(b)]{lin} gives a
much larger power saving for these exceptions.
Theorem~\ref{fixedvertex} treats a fixed covering prime on a
set of positive lower density. Theorem~\ref{eachrow} proves the
asymptotic case of Melnyk's Question~6 unconditionally.

\section{A periodic approximation at the small scale}

Write \(\e(t)=e^{2\pi it}\). For \(w\ge2\) let
\[
 W=\prod_{\ell\le w}\ell,\quad K_w(s)=\frac{W}{\phi(W)}\ind_{(s,W)=1},
 \quad S_w(n)=\frac1W\sum_{b\bmod W}K_w(b)K_w(n-b).
\]
Products indexed by \(\ell\) are over primes. Thus \(S_w\) is the
Goldbach product through \(w\). Write \(v(n)=L\ind_{\PP}(n)\),
\(I=\{1,\ldots,H\}\), \(u(s)=(H/P)\ind_{\PP\cap I}(s)\) and
\(k_w(s)=K_w(s)\ind_I(s)\). All functions on \(I\) are extended by
zero. Define the observable local average
\begin{equation}\label{mw}
 M_w(N)=\frac1H\sum_s k_w(s)v(N-s)
       =\frac{W}{\phi(W)}
          \sum_{\substack{b\bmod W\\(b,W)=(N-b,W)=1}}T_{W,b}(N).
\end{equation}
The second equality holds for \(X\) large at fixed \(w\).
Both \(M_w\) and \(Z\) vanish on odd totals.
Put \(G=Z/\alpha=H^{-1}\sum_s u(s)v(N-s)\).

For a real finitely supported \(f\), let \(C_f(t)=\sum_s f(s)f(s+t)\).
The following fourth moment evaluates exactly the arithmetic tail
needed in all the factorial moments.
\begin{lemma}\label{fourth}
For fixed \(w\ge2\),
\begin{equation}\label{tail}
 \lim_{H\to\infty} H^{-3}\sum_t C_{u-k_w}(t)^2
 =\frac23\sum_{q\nmid W}\frac{\mu(q)^2}{\phi(q)^3}.
\end{equation}
The right side tends to zero as \(w\to\infty\).
\end{lemma}
\begin{proof}
Use \(\widehat f(\beta)=\sum_s f(s)\e(\beta s)\). Parseval gives the
integral of \(|\widehat f|^4\). We may first use
\(\theta(s)=(\log s)\ind_{\PP\cap I}(s)\) in place of \(u\).
The prime number theorem with its classical error gives
\(H/P=\log H+O(1)\). Partial summation, or summation over
\(H2^{-j-1}<s\le H2^{-j}\), gives
\(\sum|u-\theta|\ll H/\log H\) and
\(\sum|u-\theta|^2\ll H/\log H\). The integers \(s<\sqrt H\) cost
\(O(\sqrt H\log^2 H)\) in the latter estimate. Hence
\(\int|\widehat{u-\theta}|^4\ll H^3/(\log H)^3\). Apply the triangle
inequality for the fourth norm.

Put \(Q=(\log H)^{24}\) and \(V(\beta)=\sum_{1\le s\le H}\e(s\beta)\).
Take the disjoint arcs \(|\beta-a/q|\le Q/H\) about reduced fractions
of denominator \(q\le Q\), on \(\mathbb R/\mathbb Z\).
On the complement Dirichlet approximation and Vaughan's prime
exponential-sum estimate \cite[Chapter~3]{vaughan} give
\[
 \sup|\widehat\theta|\ll
 (H/\sqrt Q+H^{4/5})(\log H)^4.
\]
Indeed using denominator cutoff \(\lceil H/Q\rceil\), the approximating
denominator is greater than \(Q\) and at most \(2H/Q\). Thus
the estimate before substitution is
\((Hq^{-1/2}+H^{4/5}+(Hq)^{1/2})(\log H)^4\).
Removing the proper prime powers and 2 costs \(O(\sqrt H\log^2 H)\).
The finite Fourier expansion of \(K_w\) gives
\(\sup|\widehat{k_w}|\ll_w H/Q\) on the complement.
Since \(\int|\widehat{\theta-k_w}|^2\ll_w H\log H\), its contribution
to the normalized fourth moment tends to zero.

On the arc of \(a/q\), write \(\gamma=\beta-a/q\) and \(b_q=\mu(q)/\phi(q)\).
By Siegel--Walfisz on the reduced classes and partial summation,
\(\widehat\theta(\beta)=b_qV(\gamma)+O_A(H/(\log H)^A)\) for each
fixed \(A\), uniformly on these arcs. In applying the theorem to
prefixes one may discard \(s\le\sqrt H\). On the rest all moduli are
at most a fixed power of \(\log s\). The finite Fourier coefficient of
\(K_w\) at \(a/q\) equals \(b_q\) if \(q\mid W\) and zero otherwise.
Every other frequency of \(K_w\) is at distance \(\gg1/(Wq)\) from
\(a/q\), so its contribution is \(O_w(Q)\). The arcs have total length
\(O(Q^3/H)\), allowing the preceding errors to be discarded in the
normalized integral. Also
\[
 H^{-3}\int_{-Q/H}^{Q/H}|V(\gamma)|^4\,d\gamma\longrightarrow 2/3.
\]
Here the full integral is \((2H^3+H)/3\), and the omitted tails are
\(O(H^3/Q^3)\). There are \(\phi(q)\) reduced fractions of denominator
\(q\). Finally \(\sum_q\mu(q)^2/\phi(q)^3=\prod_\ell(1+(\ell-1)^{-3})\)
converges. This proves \eqref{tail}.
\end{proof}

\section{Distinct shifted primes}

For a tuple \(\mathbf h=(h_1,\ldots,h_j)\) of distinct integers let
\(\nu_\ell\) be the number of residues it occupies modulo \(\ell\) and put
\[
 \Sg_j(\mathbf h)=\prod_\ell
 (1-\nu_\ell/\ell)(1-1/\ell)^{-j}.
\]
Use \(\Sg_{j,y}\) for the product through \(y\). We need uniformity in
the shifts and control of the dependence on \(j\) for a moment problem.

\begin{lemma}\label{sieve}
There is an absolute \(C\) with the following property. For each fixed
\(j\ge1\), on an integer interval of length \(x\) and for distinct shifts
of diameter at most \(2x\), the number of \(n\) for which all \(n+h_i\)
are primes \(>x^{1/(32j)}\) is at most
\[
 \big((Cj)^j+o_j(1)\big)\Sg_j(\mathbf h)\,x/(\log x)^j
 \qquad(x\to\infty).
\]
The threshold is uniform in the shifts and the position of the interval.
\end{lemma}
\begin{proof}
If the tuple covers all classes at a prime, that prime is at most \(j\),
and the sifted set is empty. Otherwise apply Selberg's upper sieve
with \(z=x^{1/(32j)}\) and divisor cutoff \(D=x^{1/8}\).
For squarefree \(d\) supported on primes through \(z\), the remainder
from counting the indicated congruence classes is at most
\(\prod_{\ell\mid d}\nu_\ell\). The Selberg square gives main term
\(x/G(D)\) and error at most
\(\sum_{d\le D^2}(3j)^{\omega(d)}\ll_j D^2(\log x)^{O_j(1)}\).
See \cite[Theorem~21.1]{primes}. Here \(G(D)\) sums the squarefree
divisor weights \(\prod_{\ell\mid d}\nu_\ell/(\ell-\nu_\ell)\)
through \(D\). In the full divisor product the probability that
\(\ell\mid d\) is \(\nu_\ell/\ell\). The mean of \(\log d\) is at most
\(j\log z+O(j)<\tfrac12\log D\) for large \(x\). Markov's inequality
therefore retains at least half the full product. We obtain
\[
 1/G(D)\le 2\prod_{\ell\le z}(1-\nu_\ell/\ell).
\]
Beyond \(z\), the terms in the logarithm of the normalized product
are \(O_j(\ell^{-2})\) except at primes dividing the nonzero product
of differences. The latter primes contribute
\(O_j(\log(2x)/(z\log z))\), since the product has size
\(\le(2x)^{\binom j2}\). Mertens' product then bounds the main term
as asserted, with an absolute \(C\). For each fixed \(j\), the
admissible \(\Sg_j\) are bounded below by a positive constant depending
only on \(j\), by the local factors for \(\ell\le 2j\) and the
convergent generic product at larger primes. This absorbs the sieve
remainder uniformly.
\end{proof}

\begin{lemma}\label{euler}
For fixed \(j,w\), as \(H\to\infty\),
\begin{equation}\label{gallmean}
 \frac1{H^j}\sum_{\substack{s_1,\ldots,s_j\in I\\\mathrm{distinct}}}
     \Sg_j(\mathbf s)\prod_i K_w(s_i)
 \ \longrightarrow\ \frac1W\sum_{b\bmod W}S_w(b)^j .
\end{equation}
For all \(j\ge1\) the \(j\)-th root on the right is
\(\ll\log(2j)\) with an absolute implied constant, uniformly in \(w\).
The same bound holds under restriction to even \(b\), with the
corresponding probability normalization.
\end{lemma}
\begin{proof}
Here are the tail bounds used in \eqref{gallmean} and below. For
\(d\ne0\) put \(J_B(d)=\prod_{\ell\mid d}(1+B/\ell)\).
For fixed \(a,B>0\), expansion in divisors gives
\[
 T^{-1}\sum_{1\le d\le T}J_B(d)^a
 \le \prod_\ell\big(1+((1+B/\ell)^a-1)/\ell\big)\ll_{a,B}1 .
\]
On distinct tuples \(\Sg_j\) and all of its truncated products are
bounded by \(O_j(1)\prod_{i<i'}J_{B_j}(s_i-s_{i'})\) for a fixed
\(B_j\). H\"older's inequality and the last display bound every fixed
moment over the box. This argument also works with \(s_1=0\) fixed and
the other coordinates in \([-H,H]\). For \(y>2j\) the log of the
omitted product has absolute value at most
\[
 O_j\left(\sum_{\ell>y}\ell^{-2}
    +\sum_{i<i'}\sum_{\substack{\ell>y\\\ell\mid s_i-s_{i'}}}
                         \ell^{-1}\right).
\]
The box average of the second sum on distinct tuples is
\(O_j(\sum_{\ell>y}\ell^{-2})\): a nonzero difference of absolute value
at most \(2H\) takes any prescribed value in \(O_j(H^{j-1})\)
tuples, and there are at most \(2\lfloor2H/\ell\rfloor\)
nonzero multiples of \(\ell\) in that range. Vanishing local factors
already occur before \(y\) and cause no error. Thus truncation at \(y\)
changes the mean by \(o_{y\to\infty}(1)\), uniformly in large \(H\),
by the bounded second moments and convergence in probability.
The extra factors \(K_w(s_i)\) are bounded at each fixed \(w\).

At fixed \(y\ge w\), put \(D_y=\prod_{\ell\le y}\ell\).
The truncated product is exactly
\(D_y^{-1}\sum_{n\bmod D_y}\prod_iK_y(n-s_i)\).
Averaging the \(s_i\) independently over the finite period, the mean
of \(K_w(s_i)K_y(n-s_i)\) is \(S_w(n)\) by the Chinese remainder
theorem. Repeated entries occupy \(O_j(H^{j-1})\) tuples at fixed
period. This proves \eqref{gallmean}.

For the moment bound, if \(b\) is even the factor at 2 is 2. At odd
\(\ell\) the local factor equals
\(\ell/(\ell-1)\) when \(\ell\mid b\), and
\(1-(\ell-1)^{-2}\) otherwise. The factors through \(2j+2\) have
pointwise product \(O(\log(2j))\) by Mertens. For \(\ell>2j+2\)
the mean of the \(j\)-th power of the local factor is
\(\le 1+O(j/\ell^2)\), since \(\Pr(\ell\mid b)=1/\ell\).
Independence and multiplication give the asserted bound. The infinite
product on random even residues converges almost surely since the
expected sum of the absolute logarithms in its tail tends to zero.
Bounded higher moments give convergence in every fixed \(L^p\).
Each odd local factor has mean one, so \(\E\Sg(U)=2\).
The same truncation proof on integer dyads gives
\begin{equation}\label{sclose}
 \lim_{w\to\infty}\limsup_{X\to\infty}\E|\Sg(N)-S_w(N)|^a=0
 \quad (a\ge1\text{ fixed}).
\end{equation}
Indeed the dyad is contained in \([1,2X]\), where the divisor moment
bound and the bound on the mean tail of the logarithm apply directly.
\end{proof}

\subsection*{Replacing the small primes in factorial moments}

For \(j\ge1\) and weights \(f_i\) on \(I\), set
\[
 B_j(f_1,\ldots,f_j)=\frac1{H^j}\E\!
 \sum_{\substack{s_1,\ldots,s_j\in I\\\mathrm{distinct}}}
           \prod_{i=1}^j f_i(s_i)v(N-s_i).
\]
All moments here initially use all totals.

\begin{proposition}\label{replace}
Suppose \(H\to\infty\), \(H\le X^{1-\delta}\) with \(\delta>0\)
fixed. For each fixed \(j\), replacing any or all slots in
\(B_j(u,\ldots,u)\) by \(k_w\) costs a quantity whose absolute value has
limit superior tending to zero as \(w\to\infty\), with \(X\to\infty\)
first. If also \(L/H\to0\), then, writing
\((z)_j=z(z-1)\cdots(z-j+1)\),
\begin{equation}\label{factorial}
 \lim_{w\to\infty}\limsup_{X\to\infty}
 \left|\frac{\Ee(Z)_j}{\alpha^j}-\Ee M_w^j\right|=0.
\end{equation}
\end{proposition}
\begin{proof}
By multilinearity and symmetry it suffices to place \(f=u-k_w\) in the
first slot. The remaining \(f_i\) are \(u\) or \(k_w\).
For \(j=1\) the prime number theorem gives the claim, as
\(H^{-1}\sum f=o_w(1)\) and translating the dyad by at most \(H\)
costs \(O(HL/X)\). For \(j\ge2\) write \(d_1=0,\ d_i=s_i-s_1\) and
\[
 A(\mathbf d)=\sum_s f(s)\prod_{i=2}^j f_i(s+d_i),\qquad
 B_X(\mathbf d)=\frac1X\sum_{X<n\le2X}\prod_{i=1}^j v(n-d_i).
\]
Replacing the translated dyad for \(n=N-s_1\) by the fixed dyad costs
\(O_w(HL^j/X)=o_w(1)\) after division by \(H^j\), since the
\(\ell^1\) masses of all the small weights are \(O_w(H)\).
For distinct \(d_i\), Lemmas~\ref{sieve} and~\ref{euler}'s divisor
bound give
\begin{equation}\label{uppersecond}
 \sum_{\substack{|d_i|\le H,\ i>1\\0,d_2,\ldots,d_j\ {\rm distinct}}}
                 B_X(\mathbf d)^2\ll_j H^{j-1}.
\end{equation}
Indeed the shifted primes all exceed \(X^{1/(32j)}\).
We may therefore use Cauchy--Schwarz on the distinct differences
and bound \(A\) in mean square on the whole box.

Expanding the square and summing the independent differences gives the
exact identity
\begin{equation}\label{star}
       \sum_{\mathbf d\in\mathbb Z^{j-1}}A(\mathbf d)^2
             =\sum_{t\in\mathbb Z} C_f(t)\prod_{i=2}^j C_{f_i}(t).
\end{equation}
At \(t=0\) the contribution is \(O_{j,w}((H\log H)^j)\).
For \(0<|t|<H\) we have
\[
  C_u(t)\ll H J_B(t),\qquad
  C_{k_w}(t)=(H-|t|)S_w(t)+O_w(1)
             \ll H J_B(t)+O_w(1)
\]
with absolute \(B\) and absolute main-term constants. The first
estimate follows from the two-root upper sieve of Lemma~\ref{sieve}
on an interval of length \(H\). Pairs with an entry
\(\le H^{1/64}\) cost \(O(H^{1/64}\log^2 H)\).
The second follows by periodicity. The coefficient \(S_w(t)\) is the
same for a difference and a sum since \(K_w\) is even.
By Cauchy--Schwarz, the divisor moment bound and \eqref{tail},
\[
 \limsup_{X\to\infty}H^{-j-1}\sum_{\mathbf d} A(\mathbf d)^2
 \ll_j \left(\sum_{q\nmid W}\mu(q)^2/\phi(q)^3\right)^{1/2}.
\]
The zero-shift contribution tends to zero for every fixed \(j,w\).
Cauchy--Schwarz with \eqref{uppersecond} proves the replacement claim.

With \(j\) true slots the normalized distinct sum is exactly
\(\E(Z)_j/\alpha^j\). For \(j\) periodic slots, removing the
distinctness restriction gives \(\E M_w^j\). If a tuple has \(a<j\)
distinct entries, the product of its large weights is \(L^{j-a}\)
times the product at those entries. The small weights are bounded at
fixed \(w\). By the upper sieve and the bounded mean of \(\Sg_a\),
the aggregate contribution is
\(O_{j,w}(\sum_{a<j}(L/H)^{j-a})=o_{j,w}(1)\).
For large \(X\) all the true and periodic products vanish on odd
totals, giving \eqref{factorial} after multiplying the averages by two.
\end{proof}

\begin{lemma}\label{growth}
Suppose \(L/H\to0\) and the preceding size conditions on \(H\) hold.
There is an absolute \(C_1\) such that, for all fixed \(j,w\),
\[
        \limsup_{X\to\infty}\Ee M_w^j
                      \le \big(C_1 j\log(2j)\big)^j .
\]
For \(P/L\to c\in(0,\infty)\) all fixed moments of \(Z\) are bounded.
\end{lemma}
\begin{proof}
Discard repetitions as above. Apply Lemma~\ref{sieve} on the dyad to
each distinct tuple, then use \eqref{gallmean}. Conditioning on even
totals introduces a factor two. Lemma~\ref{euler} proves the first
claim with an absolute constant. Equation \eqref{factorial}, followed
by the expansion of powers in falling factorials, proves the second.
\end{proof}

\section{The count at the critical length}

For a nonnegative random variable \(D\), denote by \(\MP(D)\) the
distribution with masses \(\E[e^{-D}D^r/r!]\), \(r\ge0\).
It is obtained by first drawing \(D\) and then a Poisson variable
of mean \(D\). All laws in this section use even totals. The
following comparison specifies a mixing variable using only ordinary
primes and a finite residue calculation. The two limits are ordered.

\begin{theorem}\label{mix}
Unconditionally, if \(\alpha=P/L\to c\in(0,\infty)\), then
\begin{equation}\label{tv}
 \lim_{w\to\infty}\limsup_{X\to\infty}
 \TV\big(\mathcal L_{\rm e}(Z),\ \MP(\alpha M_w)\big)=0 .
\end{equation}
The comparison also holds against the observed local count. For any
fixed even modulus \(V\), even class \(a\bmod V\), bounded continuous
\(F:[0,\infty)\to\mathbb R\) and integer \(r\ge0\), put
\(A=\{N\equiv a\bmod V\}\) and \(\pi_r(x)=e^{-x}x^r/r!\). Then
\begin{equation}\label{jointtest}
 \lim_{w\to\infty}\limsup_{X\to\infty}
 \left|\Ee\!\left[\ind_A F(M_w)
           \big(\ind_{Z=r}-\pi_r(\alpha M_w)\big)\right]\right|=0 .
\end{equation}
Along every sequence of \(X\) one can take a subsequence and
\(w\to\infty\) sufficiently slowly such that the actual joint law of
\(Z\), \(M_w\) and the residues of \(N\) converges to that of
\(Z_*,D,U\). Conditionally on \((D,U)\), \(Z_*\) is Poisson of mean
\(cD\), where
\begin{equation}\label{cond}
           \E[D\mid U]=\Sg(U),\qquad
           \E D^j\le (C_1j\log(2j))^j\quad (j\ge1).
\end{equation}
\end{theorem}
\begin{proof}
For an even modulus \(V\), let \(K^{(V)}(s)=
(V/\phi(V))\ind_{(s,V)=1}\) and let \(S^{(V)}\) be its normalized
convolution with itself modulo \(V\). It is the Goldbach product at
the primes dividing \(V\), including 2. If \({\rm rad}(V)\mid W\),
then for fixed \(w,V\) the prime number theorem in progressions gives
\begin{equation}\label{proj}
   \Ee[M_w(N)\mid N\equiv a\bmod V]\longrightarrow S^{(V)}(a).
\end{equation}
Indeed the conditional mean of \(v(N-s)\) is
\(K^{(V)}(a-s)+o_V(1)\), uniformly for \(s\le H\), by moving the
dyad back at cost \(O_V(HL/X)\). Average \(K_w(s)K^{(V)}(a-s)\)
over its period \(W\) and use the Chinese remainder theorem.
In particular \(\Ee M_w\to2\).

For fixed \(j,h\ge0\) the mixed factorial comparison reads
\begin{equation}\label{mixedfactorial}
 \lim_{w\to\infty}\limsup_{X\to\infty}
 \left|\Ee\!\left[\ind_A\left(\alpha^{-j}(Z)_j M_w^h
                                      -M_w^{j+h}\right)\right]\right|=0 .
\end{equation}
In the expansion on the left of the difference the \(j\) true slots
are already distinct. Each coincidence involving a periodic slot
costs a factor \(L/H\), times a bounded factor depending on \(w,j,h\).
To see this, group equal shifts. Each block contains at most one
true slot, and a product of periodic weights in that block is
bounded by a constant times a single periodic weight, or by a
constant in a block with a true slot. The large weight satisfies
\(v^b=L^{b-1}v\) for every integer \(b\ge1\). The remaining normalized
distinct sum is bounded by \(\Ee G^j M_w^{b'-j}\) for \(b'\) surviving
blocks, up to a fixed factor. Its boundedness follows by H\"older
from Lemma~\ref{growth}. The same reasoning handles repetitions in
the all-periodic sum.

On distinct slots use the replacement proof of
Proposition~\ref{replace}, telescoping through the \(j\) true slots.
To retain \(A\), first split the initial shift \(s\) by \(s\bmod V\).
Then the sum over \(n=N-s\) has a fixed progression restriction.
Its large-side second-moment bound \eqref{uppersecond} persists by
positivity, with a factor depending only on \(V\). The small
difference weight becomes \(f_b=f\ind_{s\equiv b\bmod V}\).
Its Fourier transform is an average of \(V\) translates of
\(\widehat f\) with coefficients of modulus \(1/V\).
Thus \(\|\widehat f_b\|_4\le\|\widehat f\|_4\), giving the same
vanishing tail in \eqref{star} for each of the finitely many classes.
For a single true slot the same conclusion follows directly from the
prime number theorem for the two fixed progression sums. This proves
\eqref{mixedfactorial}. The case \(j=0\) is an identity.

For the subsequence assertion choose \(w_i\to\infty\) so that the
limit superiors in \eqref{mixedfactorial} are less than \(1/i\)
for the first \(i\) choices of \(j,h,V,a\) in a countable enumeration,
and \({\rm rad}(V)\mid W_i\) for these moduli. Take \(X_i\) far enough
along the given sequence also to attain \eqref{proj} to within \(1/i\)
and the fixed-\(w_i\) moment upper bounds to that accuracy through
each required finite order. Tightness gives a further common
subsequence for \(Z,M_{w_i}\) and all the residues of \(N\).
The latter give the uniform even profinite integer \(U\).
All fixed mixed moments pass to the limits by the bounds at higher
orders and H\"older. Thus, writing \(A_U=\{U\equiv a\bmod V\}\),
\[
 \E[\ind_{A_U}(Z_*)_jD^h]
          =c^j\E[\ind_{A_U}D^{j+h}]\qquad(j,h\ge0).
\]
For fixed \(j,A_U\) these are two finite measures in the variable
\(D\) with equal moments in \(h\). Their common \(2n\)-th moment
to the power \(1/(2n)\) is \(O_{j,c}(n\log(2n))\) by
Lemma~\ref{growth}, so Carleman's criterion determines the measures
(the zero measure is immediate). Varying the residue cylinder and
the Borel set for \(D\) now gives
\(\E[(Z_*)_j\mid D,U]=(cD)^j\) almost surely for every \(j\).
These factorial moments determine the Poisson law at every finite
\(D\), for instance by summing the nonnegative binomial expansion
of \((1+t)^{Z_*}\) at \(t>0\).
Finally \eqref{proj} gives \(\E[D\mid U\bmod V]=S^{(V)}(U)\).
For \(V=i!\) the conditional means tend to \(\E[D\mid U]\), and the
products tend in \(L^2\) to \(\Sg(U)\) by Lemma~\ref{euler}.
This proves \eqref{cond}.

If either ordered comparison \eqref{tv} or \eqref{jointtest} failed,
choose \(w_i\to\infty\) with the corresponding inner limit superior
bounded away from zero. For each such cutoff there are arbitrarily
large counterexample \(X_i\), so one may enforce the same moment and
projection accuracies by passing to successively larger \(w_i,X_i\).
The joint limit just identified implies \eqref{jointtest} for each
fixed test, by bounded continuous convergence on each residue class
and on the discrete count coordinate. Both marginal count distributions
in \eqref{tv} converge to \(\MP(cD)\), using the functions \(\pi_r\).
Convergence of all the masses to a probability law on the nonnegative
integers implies total variation convergence by truncation.
Both conclusions contradict the choice of counterexamples.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{counts}]
For any subsequential limit just obtained, the mass at zero equals
\(\E e^{-cD}\). Conditional Jensen applied to \eqref{cond} proves
the first bound in \eqref{void}. Conditioning again on \(U\bmod 6\)
gives the explicit bound since \(S_3(U)\) equals \(3\) with probability
\(1/3\) and \(3/2\) with probability \(2/3\).
The notation \(S_3\) here means the two-prime product through the
cutoff \(w=3\). The density-one Goldbach theorem lets us impose
\(g(N)<\infty\). For \(r>0\) the limiting mass is
\(\E[e^{-cD}(cD)^r/r!]\). Every such \(D\) is finite and has mean 2,
so this mass is positive. If the limit inferior were zero, take a
sequence on which it tends to zero and apply Theorem~\ref{mix} to
that sequence. The positive limiting mass gives a contradiction.
For a fixed even residue class use the joint limit in
Theorem~\ref{mix}. Its conditional mean of \(D\) is
\(S^{(V)}(a)>0\), giving the same positivity argument. Conditional
Jensen inside that class gives its stated void bound.
\end{proof}

\section{Recovering the distribution of ordinary primes}

The next identity isolates the diagonal contribution from choosing the
same small prime twice. It also shows which short-interval prime counts
can be recovered from the Goldbach asymptotic. All norms below use
all integer endpoints \(N\in(X,2X]\).
For a reduced frequency \(a/d\) write
\[
 H_{a/d}(N)=H^{-1}\sum_{N-H\le n<N}v(n)\e(-an/d),
 \qquad b_d=\mu(d)/\phi(d).
\]
For \(d=1\) use the frequency \(0\) and \(b_1=1\).
For \(W=\prod_{\ell\le w}\ell\), set
\[
 V_w(X)=\sum_{d\mid W}b_d^2
          \sum_{a\bmod d}^{*}\norm{H_{a/d}-b_d}^2 .
\]
Every term is nonnegative and every fixed reduced squarefree frequency
has a nonzero coefficient in this sum.

\begin{proposition}\label{variance}
Suppose \(H\to\infty,\ H\le X^{1-\delta}\) for fixed \(\delta>0\)
and \(\liminf P/L>0\). Unconditionally,
\begin{equation}\label{varsplit}
 \lim_{w\to\infty}\limsup_{X\to\infty}
 \left|\norm{G-\Sg}^2-\alpha^{-1}-V_w(X)\right|=0 .
\end{equation}
For each fixed \(w\), \(\norm{M_w-S_w}^2=V_w(X)+o_w(1)\).
\end{proposition}
\begin{proof}
Here \(L/H=O(1/\log H)\to0\). By the prime number theorem on the
translated dyads, \(\E G=1+o(1)\). The diagonal in \(\E G^2\) is
exactly \(\E Z/\alpha^2=\alpha^{-1}(1+o(1))\).
The distinct terms in \(\E G^2\) and \(\E M_w^2\) differ by
\(o_{w\to\infty}(1)\) in limit superior, by
Proposition~\ref{replace}. The repeated periodic term is \(o_w(1)\).
It follows also from Lemma~\ref{growth} that \(\limsup_X\norm G\)
and \(\sup_w\limsup_X\norm{M_w}\) are finite.
For every fixed \(w\),
\begin{equation}\label{perproj}
 \E[G S_w(N)]\to\frac1W\sum_{a\bmod W}S_w(a)^2,\qquad
 \E[M_w S_w(N)]\to\frac1W\sum_{a\bmod W}S_w(a)^2 .
\end{equation}
For \(G\) this follows as in \eqref{proj}, now using the prime number
theorem also for the small primes in each class modulo \(W\).
The finitely many small prime divisors of \(W\) have mass \(O_w(1/P)\).
The same calculation for \(M_w\) uses only periodicity of the small
weight. With \eqref{sclose} and Cauchy--Schwarz these facts prove
\eqref{varsplit} with \(\norm{M_w-S_w}^2\) in place of \(V_w(X)\).

The finite Fourier expansion of \(K_w\) has coefficients \(b_d\) at
the reduced fractions of denominator \(d\mid W\).
Its normalized cyclic convolution \(S_w\) has coefficients \(b_d^2\).
Thus
\[
 M_w(N)-S_w(N)=
  \sum_{d\mid W} b_d\sum_{a\bmod d}^{*}
       \e(aN/d)\big(H_{a/d}(N)-b_d\big).
\]
Average the squared norm also over \(N+t\), \(0\le t<W\). Shifting
the dyad by \(t\) costs \(O_w(L^2/X)\), since the summands before
squaring are \(O_w(L)\). In each window replace \(H_{a/d}(N+t)\) by
\(H_{a/d}(N)\). Their pointwise difference is \(O_w(L/H)=o_w(1)\).
This replacement is in norm before squaring. The initial squared norm
is bounded at fixed \(w\), as proved above, so the squared norms differ
by \(o_w(1)\). The resulting finite sum is diagonal by orthogonality
in \(t\bmod W\), giving exactly \(V_w(X)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{equiv}]
For fixed squarefree modulus \(m\), the family of transforms
\(H_{a/d}\) for \(d\mid m\) is the full discrete Fourier transform of
the class counts \(T_{m,b}\). For \(X\) large the nonunit classes
have zero count. The Fourier transform of the vector equal to
\(1/\phi(m)\) on the units and zero elsewhere has entries \(b_d\) at
these fractions. Finite Fourier inversion thus identifies \eqref{pnt}
with \(V_w(X)\to0\) for each fixed \(w\). The \(V_w\) increase with
\(w\), so \eqref{varsplit} shows that \eqref{pnt} is equivalent to
\begin{equation}\label{minvar}
                   \norm{G-\Sg}^2-\alpha^{-1}\longrightarrow0 .
\end{equation}
In particular this proves the supercritical equivalence, since \(G\)
and \(\Sg\) both vanish on odd integers.

At the critical length, if \eqref{pnt} holds, \eqref{mw} gives
\(M_w(N)-S_w(N)\to0\) in mean square for each fixed \(w\).
Use \eqref{tv}, then the limiting distribution of the periodic
\(S_w\) on even residues, and let \(w\to\infty\). This proves
assertion 2. Taking \(r=0\) gives assertion 3.

Conversely assume assertion 3, and start with any sequence of \(X\).
On the subsequence in Theorem~\ref{mix}, equality in \eqref{void}
and strict convexity of \(e^{-cx}\) give \(D=\Sg(U)\) almost surely.
The bounded higher moments of \(Z\) allow passage of the second
factorial moment to the limit, so
\(\Ee(Z)_2/\alpha^2\to\E\Sg(U)^2\) along this subsequence.
From \eqref{perproj} and \eqref{sclose},
\(\Ee[G\Sg(N)]\to\E\Sg(U)^2\), and
\(\Ee\Sg(N)^2\to\E\Sg(U)^2\).
Since \(\E G\to1\), adding the diagonal in \(\E G^2\) proves
\eqref{minvar} along the subsequence. Every starting sequence admits
this extraction, which proves \eqref{minvar} and hence \eqref{pnt}.
\end{proof}

\section{Consequences for the size of the least prime}

\begin{proof}[Proof of Corollary~\ref{concrete}]
For the lower bound it is helpful to center the count at its actual
periodic approximation. The same two-slot replacement gives
\begin{equation}\label{actual}
 \lim_{w\to\infty}\limsup_{X\to\infty}
       \left|\norm{G-M_w}^2-\alpha^{-1}\right|=0
 \qquad(\liminf P/L>0).
\end{equation}
In fact all three distinct-slot terms in the square reduce to
\(B_2(k_w,k_w)\). The true diagonal is \(\alpha^{-1}(1+o(1))\).
The mixed and periodic diagonals are \(O_w(L/H)\), since
\(v^2=Lv\) and \(H^{-1}\sum_su(s)k_w(s)=O_w(1)\).

Suppose \(H\ge X^{1/15+\eps}\). Apply Koukoulopoulos
\cite[Theorem~1.3]{short} with \(x=2X\), \(h=H\), \(Q=W\) fixed and
a smaller positive margin in the exponent. The inequality
\(Q^2\le h/x^{1/15+\eps/2}\) holds for all large \(X\).
The number of bad pairs of a modulus and an integer start is
\(O_{A,\eps}(Wx/L^A)\). In particular at modulus \(W\) all reduced
classes satisfy the lower bound simultaneously for all but \(o_w(X)\)
starts. Taking start \(N-H-1\) and replacing \(\log p=L+O(1)\)
by \(L\) gives \(T_{W,b}\ge c'_\eps/\phi(W)\), with a positive constant
independent of \(w\). By \eqref{mw}, \(M_w\ge c'_\eps S_w(N)\)
there. On even residues \(S_w(N)\ge2C_2\).
Now \(\alpha^{-1}\to0\). Chebyshev's inequality in \eqref{actual},
with \(X\to\infty\) before \(w\to\infty\), proves the lower bound.

For \(H\ge X^{1/6+\eps}\), use \cite[Theorem~1.1 and the paragraph
following it]{short} with the classical zero-density exponent
\(12/5+\eps'\), taking \(\eps'\) and the margin in that theorem
sufficiently small. With \(Q\) fixed it gives, for each fixed reduced
class, mean absolute error \(O_{A,\eps}(H/L^A)\) for the log-weighted
count on a dyad of starts. Integer \(H\) makes this count constant
between successive integer starts. The two dyads based at \(X/2\)
and \(X\) cover the starts \(N-H-1\). The pointwise log-weighted
count divided by \(H\) is \(O(L)\). The arbitrary logarithmic saving
therefore gives mean-square convergence. Replacing the weight by \(L\)
changes that normalized count by a relative \(O(1/L)\). This proves
\eqref{pnt}.

Under Dirichlet GRH, the Prachar bound
\cite[\S2, (2)]{gmp} for the von Mangoldt count in one fixed
reduced class on \((y,y+H]\) is
\[
 \int_x^{2x}\left|\psi(y+H;m,b)-\psi(y;m,b)-H/\phi(m)\right|^2dy
                  \ll xH\log^2(mx),\qquad 1\le H,m\le x .
\]
Use the same dyads. The normalized mean square is \(o(1)\) if
\(H/L^2\to\infty\). Removing proper prime powers costs \(o(1)\)
in this norm. There are \(O(\sqrt X\log X)\) such powers in the
covered range, each of weight \(O(L)\) and present in at most \(H\)
windows. Their normalized first moment is \(O(X^{-1/2}L^2)\) and
the normalized count is pointwise \(O(L)\). Replace \(\log p\) by
\(L\) as above and apply Theorem~\ref{equiv}. Finally
\(\Sg(N)\ge2C_2\) on even totals, so \eqref{hl} gives the existence
conclusion.
\end{proof}

A concrete consequence concerns searching the primes \(3,5,7,\ldots\)
in order for the first successful summand. On an even total with a
representation, let \(J(N)\) be the index of the first success in this
list. Put \(J(N)=g_0(N)=0\) if the total has no representation and
\(g_0(N)=g(N)\) otherwise. Let
\(A=\prod_p(1-1/(p(p-1)))\) be Artin's constant.

\begin{corollary}\label{artin}
Unconditionally,
\[
 \liminf_{X\to\infty}\frac{\Ee J(N)}{\log X}\ \ge\ \frac A{C_2},
 \qquad
 \liminf_{X\to\infty}\frac{\Ee g_0(N)}{\log X\log\log X}
                         \ \ge\ \frac A{C_2}.
\]
The constant is \(\tfrac12\prod_{p>2}(1+1/(p^2(p-2)))\).
\end{corollary}
\begin{proof}
For fixed \(t>0\), apply Theorem~\ref{counts} first with \(H\) the
\(\lfloor tL\rfloor\)-th odd prime and then with \(H=\lfloor tL\log L\rfloor\).
The two probabilities of exceeding \(t\) for the respective normalized
variables have lower limit at least \(\E e^{-t\Sg(U)}\).
Fatou's lemma applied to the integrals of their tails gives
\(\E[1/\Sg(U)]\) as a lower bound in each case. Since \(\Sg(U)\ge2C_2\),
we can compute this expectation by finite products followed by a limit.
The reciprocal of the enhancement \((p-1)/(p-2)\) occurs with
probability \(1/p\). The mean factor is \(1-1/(p(p-1))\).
The factor at 2 in \(A\) is \(1/2\), giving \(A/C_2\).
Dividing the two local factors yields the last product.
\end{proof}

Oliveira e Silva, Herzog and Pardi \cite[Algorithm~1.3 and Table~2]{ohp}
report an empirical mean final prime index of about \(0.557\log N\)
in their computation up to \(4\cdot10^{18}\). Their indexing includes
the prime 2, so their final index for a represented total is \(J(N)+1\).
In the Table~2 samples near \(1.5\cdot10^{12}\) and \(10^{18}\),
the mean \(J\) divided by the natural logarithm of the sample's
representative size is about \(0.520\) and \(0.533\), respectively.
Both lie below \(A/C_2=0.56646\ldots\). In index units the respective
deficits are about \(1.30\) and \(1.39\). Corollary~\ref{artin}
concerns a limit inferior and gives no rate of convergence.

\subsection*{Exceptional sets at polynomial lengths}

For polynomial \(H\), one can retain the exceptional-set saving in the
short-interval prime input. This also gives a short proof of the
polynomial lower bound independent of the factorial-moment argument.
Write \(c_q(n)=\sum_{a\bmod q}^{*}\e(an/q)\) and \(b_q=\mu(q)/\phi(q)\).
For \(Q\ge1\) put
\[
 D_Q(s)=\sum_{q\le Q}b_qc_q(s),\qquad
 \Sigma_Q(N)=\sum_{q\le Q}b_q^2c_q(N).
\]
The cutoff is on the denominator of each frequency.

\begin{proposition}\label{quant}
Fix \(0<\theta<1\) and \(H=\lfloor X^\theta\rfloor\).
If \(\theta>1/15\), then unconditionally there is \(c_\theta>0\)
such that, for each \(A>0\),
\[
 \#\{X<N\le2X:2\mid N,\ Z(N)<c_\theta P/L\}
                      \ll_{\theta,A} X L^{-A}.
\]
The constants may be Siegel-ineffective.
Under Dirichlet GRH, for every \(0<\theta<1\) there are
\(c_\theta,\delta_\theta>0\) such that the number of even \(N\) in
the dyad with \(Z(N)<c_\theta P/L\) is \(O_\theta(X^{1-\delta_\theta})\).
One may take any fixed \(0<c_\theta<2C_2\), allowing the implied
constant to depend on \(c_\theta\).
\end{proposition}

\begin{proof}
Write \(\theta_H(s)=(\log s)\ind_{\PP\cap I}(s)\) and
\(V(\gamma)=\sum_{s\in I}\e(s\gamma)\).
For every prescribed \(B>0\), if \(Q=L^{K}\) with
\(K>4B+20\), then
\begin{equation}\label{cutoff}
 \sup_\xi\left|\widehat{\theta_H}(\xi)
             -\sum_{s\in I}D_Q(s)\e(s\xi)\right|
                         \ll_{\theta,B,K}H L^{-B}.
\end{equation}
To see this, set \(R=Q^4\) and use the disjoint arcs of width \(R/H\)
about the reduced fractions with denominator \(r\le R\).
Off the arcs Vaughan's bound in the proof of Lemma~\ref{fourth}
is \(O((H/\sqrt R+H^{4/5})L^4)\). Each term of the finite
model is \(O(H/R)\) before multiplication by its coefficient, and
\(\sum_{q\le Q}\phi(q)|b_q|\le Q\).
On an arc at \(a/r\), Siegel--Walfisz and partial summation give
\(b_rV(\xi-a/r)+O_{\theta,B,K}(HL^{-B})\).
Every other frequency of the model is at distance at least
\(1/(2RQ)\), and costs \(O(RQ^2)\) in total. For \(r\le Q\)
the central coefficients agree. For \(Q<r\le R\), use
\(|b_r|\ll r^{-1/2}\). This proves \eqref{cutoff}.

Two estimates apply to either choice of \(Q\) below. For a sequence
\(v_0\) supported in \([X,2X]\) with \(|v_0|\ll L\), Parseval on
\(\mathbb Z\) bounds the normalized mean-square replacement error by
\begin{equation}\label{shortspectral}
 \frac1X\sum_N\left|\frac1H\sum_{s\in I}
            (\theta_H(s)-D_Q(s))v_0(N-s)\right|^2
 \ll \frac{L^2}{H^2}
       \sup_\xi|\widehat{\theta_H-D_Q\ind_I}(\xi)|^2.
\end{equation}
Also
\begin{equation}\label{ramsaving}
                      \E|\Sg(N)-\Sigma_Q(N)|\ll Q^{-1/2}.
\end{equation}
Indeed the full absolutely convergent Ramanujan series at each nonzero
\(N\) has Euler factors \(1+c_p(N)/(p-1)^2\), including the factor
at 2. Since \(|c_q(N)|\le(q,N)\) for squarefree \(q\), its dyadic
mean is at most \(2\tau(q)\), by
\((q,N)=\sum_{d\mid(q,N)}\phi(d)\) and the count of multiples in
\([1,2X]\). The series
\(\sum_q q^{1/2}\mu^2(q)\tau(q)/\phi(q)^2\) converges.

For the unconditional assertion use the minorant \(\rho\) in the proof
of Koukoulopoulos's Theorem~1.3, specifically \cite[\S5, (5.2)]{short}.
It is bounded, is supported on integers free of prime factors below
\(x^{1/100}\), and satisfies \(\rho\le\ind_{\mathrm{primes}}\). Take
\(x=X\), \(h=H\) and \(Q=L^K\), so \(Q^2\le h/x^{1/15+\eps'}\)
for some fixed \(\eps'>0\). With \(y=N-H-1\), discard \(O(H+1)\)
endpoints so that \(y\in[X,2X)\) and the full window lies in \([X,2X]\).
For each fixed \(D>0\), (5.2) and Markov's inequality give, outside
\(O_{\theta,D}(X/L^D)\) integer endpoints,
\[
 \max_{q\le Q}\max_{(r,q)=1}
 \left|\frac L H\sum_{\substack{N-H\le n<N\\n\equiv r\bmod q}}
       \rho(n)-\frac{c_1 L}{\phi(q)\log y}\right|\le L^{-D}.
\]
Use (5.2) with a sufficiently large exponent depending also on \(K,D\).
Integer \(H\) makes the sum constant on each unit interval of starts,
and changing \(\log y\) across it costs \(O(1/X)\) after normalization.
Here \(c_1=c_1(\theta)>0\). On these windows the nonunit classes carry
zero weight. Since the sum of \(\e(-an/q)\) over the units is
\(\mu(q)\) for \((a,q)=1\), it follows that
\[
 \frac1H\sum_{s\in I}D_Q(s)L\rho(N-s)
              =\frac{c_1L}{\log y}\Sigma_Q(N)+O(Q^2L^{-D}).
\]
The factor \(Q^2\) bounds the sum of \(\phi(q)|b_q|\) over frequencies
and residue classes with their multiplicities. Choose \(B,K,D\) in
that order large enough in terms of \(A\).
Equations \eqref{cutoff}--\eqref{ramsaving}, Chebyshev and Markov then show
that the convolution with \(\theta_H\) is at least a fixed positive
constant outside \(O_{\theta,A}(X/L^A)\) even endpoints, since
\(\Sg(N)\ge2C_2\) there. The small weight is nonnegative, so replacing
the signed minorant by the prime indicator only increases the count.
Dividing by \(L\log H/H\) gives the first assertion by the prime number
theorem.

For the conditional assertion set
\(\eta=\min(\theta,1-\theta)/100,\ Q=X^\eta,\ R=Q^4\).
Under Dirichlet GRH the prime number theorem in a reduced class through
\(t\le H\) has log-weighted error \(O(\sqrt H\log^2(2HX))\), uniformly
for \(r\le R\), by the classical explicit formula
\cite[Chapter~19]{dav}. Summing the classes and using partial summation
on an arc costs \(O(R^2\sqrt H L^2)\). Primes dividing the modulus
contribute \(O(\log r)\) before partial summation. The same minor arcs,
spacing and \(Q<r\le R\) bounds now give a supremum in
\eqref{shortspectral} of \(O_\theta(H X^{-\eta/3})\).
Take \(v_0=\Lambda\ind_{[X,2X]}\).
For each \(q\le Q\) and each reduced class the normalized window count
of \(\Lambda\) differs from \(1/\phi(q)\) in \(L^2\) norm by
\(O(L/\sqrt H)\), by \cite[(2)]{gmp} on the starts retained above.
The nonunit prime powers for any one modulus have total weight
\(O(L^2)\) throughout \([X,2X]\), since each prime dividing \(q\)
contributes \(O(L)\).
Expanding \(D_Q\) as above and applying the triangle inequality in
\(L^2\) costs \(O(Q^2 L/\sqrt H+Q^2 L^2/H)\).
The cost in normalized first moment of removing proper prime powers
from the \emph{actual} large slot is \(O(X^{-1/2}L^2)\),
by summing over \(s\) first and using \(\sum\theta_H\ll H\).
Hence \eqref{ramsaving} and the positivity of \(\Sg\) give the result
with, for instance, \(\delta_\theta=\eta/5\). The discarded boundary
also satisfies this bound.
\end{proof}

\paragraph{A weaker zero hypothesis for the power saving.}
Suppose that \({\rm QRH}(7/8)\) holds: every nontrivial zero of the
Riemann zeta function and of every primitive Dirichlet \(L\)-function
has real part at most \(7/8\), including real zeros. Under this
hypothesis, the power-saving conclusion of Proposition~\ref{quant}
holds for every fixed \(1/6<\theta<1\). The following details explain
the role of the zero bound.

Choose \(b>12/5\) so close to \(12/5\) that
\(u=2-b(1-\theta)>0\). The established hybrid zero-density estimate
\cite[(1.2) and its following paragraph]{short} counts zeros of
primitive characters of conductor \(\le Q\) up to height \(T\) by
\(O_b((Q^2T)^{b(1-\sigma)}\log^{O(1)}(2QT))\) to the right of
\(\sigma\ge1/2\). Take
\[
 \eta=\min(\theta,1-\theta,u)/(10000(1+b)),\qquad
 Q=X^\eta,\quad R=Q^4,\quad T=X^{1-\theta+12\eta}.
\]
At the small scale the explicit formula under the stated hypothesis
gives prime-counting error \(O(H^{7/8}L^2)\) in each reduced class
through \(t\le H\), uniformly for moduli at most \(R\).
For instance truncate at height \(H\) and sum
\(1/(1+|\Im\rho|)\ll L^2\) per character, using the symmetry of
the zeros to bound \(|\rho|\) away from zero.
The arc argument in Proposition~\ref{quant}, with error
\(O(R^2H^{7/8}L^2)\), gives the same \(HX^{-\eta/3}\) bound.

At the large scale use the truncated explicit formula at the two
half-integer endpoints \(N-1/2\) and \(N-H-1/2\).
For a primitive character and its principal term removed, the window
sum divided by \(H\) differs by \(O(X^{-12\eta}L^2)\) from
\[
   -\frac1H\int_{N-H-1/2}^{N-1/2}
                         \sum_{|\Im\rho|\le T} y^{\rho-1}\,dy .
\]
The endpoint remainder \(O((X/T)\log^2(2XQT))\) follows from the
explicit formula at half integers \cite[Chapter~19]{dav}.
Changing to an induced character costs \(O(L^2/H)\).
Cauchy--Schwarz inside each window and its multiplicity at most \(H\)
on taking the average over integer \(N\) bound the squared norm of
this integral by
\[
 \frac1X\int_{X/2}^{2X}\left|\sum_{|\Im\rho|\le T}y^{\rho-1}\right|^2dy
 \ll L^2\sum_{|\Im\rho|\le T}X^{-2(1-\Re\rho)} .
\]
Indeed each pair of zeros contributes at most
\(O(X^{\Re\rho+\Re\rho'-2}/(1+|\Im\rho-\Im\rho'|))\).
The row sums of this last kernel are \(O(L^2)\) by the standard
unit-interval zero count for one character, and \(2ab\le a^2+b^2\).

For \(\Re\rho<1/2\) the sum on the right is \(O(TL/X)\) per character.
Partial summation on \(1/2\le\sigma\le7/8\) using the hybrid
density bound costs at most \(O_b(L^{O(1)} X^{-u/16})\), since
\(2-b(1-\theta+14\eta)>u/2\) and \(1-\sigma\ge1/8\).
Consequently the normalized window error in one reduced class is
\(O_\theta(X^{-5\eta})\) in \(L^2\), by character orthogonality and
the triangle inequality. The \(O(Q^2)\) cost of the Ramanujan
expansion still leaves a power saving. Equation~\eqref{ramsaving},
the proper-power bound and the argument of Proposition~\ref{quant}
complete the proof. The hypothesis includes the principal primitive
factor and needs no additional logarithmic gap for real zeros.

\section{A covering prime for a Goldbach pair}

Following Melnyk \cite{mel}, let \(a_*(N)\) be the least odd prime \(a\)
for which \(N=p+q\) with odd primes \(p,q\), \(a<q\), and
\(\binom{N-a}{p}\) odd. Give it the value \(+\infty\) if no such
triple exists. By Lucas's congruence this last condition means that
adding \(p\) and \(q-a\) in binary involves no carry. Melnyk's
Theorem A uses the sufficient condition \(q-a\equiv0\bmod M\), where
\(M>p\) is a power of two. His Question 5 asks in particular for a
density-one exponent below \(8/33\).

\begin{theorem}\label{cover}
Unconditionally, for each \(\kappa>1/15\) and every \(A>0\),
\[
 \#\{N\le x:2\mid N,\ a_*(N)>N^\kappa\}
                 \ll_{\kappa,A} x(\log x)^{-A}.
\]
The thresholds may be Siegel-ineffective. If \(P/L\to c>0\) is finite,
then, outside \(o(X)\) even endpoints, \emph{every} representation
counted by \(Z(N)\) admits a covering prime \(a\le2H\).
Under Dirichlet GRH, almost every even \(N\) has
\(a_*(N)\le(\log N)^2\omega(N)\) for every fixed nondecreasing
function \(\omega(t)\) tending to infinity.
\end{theorem}

Under Dirichlet GRH, Corollary~\ref{concrete}(2) already combines with
Melnyk's Corollary~A2 to give \(a_*(N)\le(\log N)^{4+o(1)}\)
for almost all even \(N\). Indeed one may take
\(p\le(\log N)^2\log\log N\) and then \(a\le(p\log(2p))^2<q\).
Theorem~\ref{cover} gives exponent two with the displayed divergent factor.

There is also a shorter proof of the requested strict improvement over
\(8/33\). By Proposition~\ref{quant} one may take \(p\le N^\theta\)
for any fixed \(\theta>1/15\), apart from the indicated exceptional
set. Chang's least-prime theorem \cite[Corollary~11]{chang}, applied
to the class of \(q\) modulo the least power of two greater than \(p\),
gives \(a\ll_\epsilon (2p)^{12/5+\epsilon}\). The prime is odd and is
below \(q\) for suitable \(\theta\) and all large \(N\).
Melnyk \cite[Remark~6]{mel} already combines his Theorem~A with Chang's
Corollary~11. Inserting the small summand from Proposition~\ref{quant}
in his argument gives every exponent \(>4/25\).
The following argument uses the zero digits of \(p\) as well.
For earlier uses of Fourier estimates in digit restrictions on primes,
see Bourgain \cite{bourg} and Maynard \cite{may}. Melnyk
\cite[\S9(c)]{mel} observes the factorization
\(\sum_{x\preceq m}\e(x\alpha)=\prod_{j:m_j=1}(1+\e(2^j\alpha))\)
and suggests the circle method. Here both the binary mask and its
translate are averaged. The notation \(x\preceq m\) means that each
one bit of \(x\) is a one bit of \(m\).

\begin{lemma}\label{binary}
Let \(M=2^k\). Choose odd \(u,r\) independently and uniformly in
\([0,M)\). With probability \(1-O_A(k^{-A})\), for every fixed \(A>0\),
there is an odd prime \(a<M\) for which the least nonnegative residue
of \(r-a\bmod M\) has zeros in all the one positions of \(u\).
\end{lemma}
\begin{proof}
Set \(f(n)=(\log n)\ind_{\PP}(n)\) on \(0\le n<M\), taking it to be
zero at 0 and 1. Use the normalized cyclic Fourier coefficients
\(\widehat f(j)=M^{-1}\sum_{n<M} f(n)\e(jn/M)\).
Average \(f(r-d)\), on the cycle, over the uniform submasks \(d\)
of the \(k\)-digit complement of \(u\), and call the result \(F_u(r)\).
All \(d\) are even. The frequencies \(0,M/2\) give exactly
\(2\widehat f(0)\ind_{2\nmid r}\), with \(\widehat f(0)\to1\).
Cyclic Parseval and independence of bits \(1,\ldots,k-1\) of \(u\)
give the squared deviation, averaged over \(u\) odd and all \(r\), as
\begin{equation}\label{digitenergy}
 \sum_{j\ne0,M/2}|\widehat f(j)|^2
  \prod_{h=1}^{k-1}\big(1-\tfrac12\sin^2(\pi 2^h j/M)\big).
\end{equation}
Indeed a free bit of \(d\) contributes \((1+\e(2^h j/M))/2\) to its
transform. Conditioning on \(r\) odd multiplies this deviation by two.

Count transitions between adjacent digits in the full length-\(k\)
word for \(j\), including leading zeros. Each pair \(01\) or \(10\)
puts the corresponding fractional part of \(2^hj/M\) in
\([1/4,3/4]\). At most one such pair is lost by omitting \(h=0\).
Thus, for words with at least \(B\log k\) transitions the product is
\(\ll(3/4)^{B\log k}\). Since
\(\sum_j|\widehat f(j)|^2\ll k\), their contribution is \(O_A(k^{-A})\)
on choosing \(B=B(A)\) large enough. The other words number at most
\(2\sum_{l\le B\log k}\binom{k-1}{l}=\exp(O_B((\log k)^2))\).

Put \(D=\exp((\log k)^3)\). Dirichlet approximation gives a reduced
\(a/b\) within \(2D/(bM)\) of \(j/M\) on the circle with \(b\le M/D\).
If \(D<b\le M/D\), Vaughan's bound
\cite[Chapter~3]{vaughan} gives
\(|\widehat f(j)|\ll k^4(D^{-1/2}+M^{-1/5})\). The usual choice
of the integer Dirichlet cutoff also gives \(|j/M-a/b|\le b^{-2}\).
If \(b\le D\) has an odd prime divisor, take
\(J=\lfloor k-4\log_2 D\rfloor\).
The fraction is at distance at least \(1/(b2^J)>2D/M\) from any
boundary of a binary interval of length \(2^{-J}\). Its first \(J\)
digits therefore agree with those of \(j/M\). Every multiple \(2^ha/b\)
has distance at least \(1/b\) from an integer, so a run of identical
digits has length at most \(1+\log_2 b\). There are
\(\gg k/\log D>B\log k\) transitions for large \(k\), a contradiction.

It remains that \(b\le D\) is a power of two (including 1). The
classical prime number theorem in progressions with its possible
exceptional real character \cite[Chapters~19--20]{dav} gives
\(\sum_{p\le t,\ p\equiv v\bmod b}\log p
=t/\phi(b)+O(t e^{-c\sqrt{\log t}})\) for every reduced class,
uniformly for \(\sqrt M\le t\le M\) and \(b\le D\).
Indeed \(\log D=o(\sqrt{\log M})\), and the only nonprincipal
primitive real conductors dividing a power of two are \(4\) and \(8\).
Their fixed real zeros are bounded away from 1. The omitted initial
segment and the prime 2 cost \(O(\sqrt M\log M)\) per class.
Partial summation with \(\gamma=j/M-a/b\), summing the classes, yields
\[
 \widehat f(j)=\frac{\mu(b)}{\phi(b)M}
               \sum_{0\le s<M}\e(s\gamma)+O(e^{-c'\sqrt k}).
\]
The factors \(b(1+M|\gamma|)\ll D^2\) are absorbed by the error.
Since \(b\mid M\), the geometric sum vanishes unless \(\gamma=0\)
on the circle. In that case the coefficient vanishes for \(b\ge4\).
The two remaining frequencies were already removed. These bounds
summed over the low-transition words make \eqref{digitenergy}
\(O_A(k^{-A})\). An empty translate has \(F_u(r)=0\) and hence a
deviation bounded away from zero on odd \(r\). This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cover}]
Take the least power of two \(M>H\), so \(H<M\le2H\).
Let \(Z_{\rm bad}(N)\) count small summands \(p\) for which the pair
\((u,r)=(p,(N-p)\bmod M)\) is exceptional in Lemma~\ref{binary}.
For each such pair of residues there are
\(O_\delta(X/(\phi(M)L))\) possible primes \(q=N-p\) in the dyad
enlarged by \(H\), by Brun--Titchmarsh since \(M\le2X^{1-\delta}\).
Even if all exceptional \(u\)'s were prime, the bound
\(O_B(M^2(\log M)^{-B})\) on the number of pairs gives
\begin{equation}\label{badprime}
                  \Ee Z_{\rm bad}\ll_{\delta,A}\alpha(\log H)^{-A}
                    \qquad(A>0).
\end{equation}
For a good pair the odd prime \(a<M\) is smaller than \(q\).
The low \(k\) bits of \(q-a\) are disjoint from those of \(p\).
Since \(p<M\), addition is carry-free in every position.
For polynomial \(H=\lfloor X^\theta\rfloor\) with
\(1/15<\theta<\min(\kappa,1)\), Proposition~\ref{quant} and
\eqref{badprime} leave a good pair outside \(O_A(XL^{-A})\) even
endpoints. Also \(2H\le N^\kappa\) eventually. Summing the dyads above
\(\sqrt x\) preserves this exceptional bound. Smaller totals cost
\(O(\sqrt x)\). For bounded \(\alpha\), Markov's inequality in
\eqref{badprime} excludes even one bad pair outside \(o(X)\)
endpoints. For the GRH assertion take
\(H=\lfloor L^2\min(L,\sqrt{\omega(X)})\rfloor\).
Corollary~\ref{concrete}, \(\Sg(N)\ge2C_2\) on even totals, and
\eqref{badprime} again leave a good pair almost everywhere.
\end{proof}

\subsection*{One prescribed vertex}

There is an unconditional positive-density result for the fixed-vertex
Question 4 of \cite{mel}. The small summand in the following assertion
can itself be polylogarithmic.

\begin{theorem}\label{fixedvertex}
Fix an odd prime \(a\) and \(C>24/5\). For some
\(\gamma_C>0\) a positive lower proportion of even \(N\in(X,2X]\)
have at least \((\log X)^{\gamma_C}\) distinct Goldbach
representations \(N=p+q\) with
\[
           p\le(\log X)^C,\qquad q>a,\qquad \binom{N-a}{p}
                     \ \text{odd}.
\]
This is unconditional. In particular \(a_*(N)=3\) on a set of positive
lower density. Question 4 asks whether the density for \(a=3\) is one.
\end{theorem}
\begin{proof}
Choose real \(D>2\), \(K>12/5\) with \(DK<C\).
Take powers of two \(B=2^l\asymp L^D\) and \(M\asymp B^K\) with
\(B\mid M\). Use complete blocks \(N=a+Mt+Bv+s\) contained in the
dyad, with \(0\le v<M/B\) and \(s\) odd, \(0<s<B\).
The discarded endpoints have total length \(O(M)\).
Under the uniform choice on these blocks, \(t,v,s\) are independent
with their uniform interval laws. For a given \(s\), let
\(\mathcal D_s\) consist of its even binary submasks, and let
\(J_s=|\mathcal D_s|=2^{\mathrm{popcount}(s)-1}\), where popcount
counts one digits. For \(d\in\mathcal D_s\) consider
\begin{equation}\label{twoblocks}
           p=Bv+s-d,\qquad q=Mt+a+d .
\end{equation}
The bits of \(p\) and \(q-a=Mt+d\) are disjoint: the bits of \(d\)
were removed from \(s\), the middle bits belong only to \(Bv\), and
the high bits only to \(Mt\). Thus each prime pair is covered by \(a\).
Different \(d\)'s give different small summands \(p<M\).

Uniformly in \(s,d\), the chance over \(v\) of a prime
\(Bv+s-d\) is \(\gg_K1/\log M\). Indeed \(s-d\) is an odd
class modulo \(B\). The asymptotic (8.4)--(8.5) displayed in the
proof of Chang's Corollary~11 \cite{chang} gives
\(\psi(M;B,s-d)=(1+o(1))M/\phi(B)\) for \(M\asymp B^K\) and
\(K>12/5\). The exceptional term there has coefficient zero for
large powers \(B\) of two. The real nonprincipal primitive conductors
dividing \(B\) are 4 and 8, and their fixed \(L\)-functions have no
real zero in the shrinking region of Chang's Theorem~10. The constraint
\(C>24/5=2(12/5)\) combines this progression exponent with \(D>2\).
A larger required value of \(K\) raises the resulting threshold for \(C\). The proper powers contribute
\(O(\sqrt M\log^2 M)=o(M/\phi(B))\).
Over \(t\) the chance of a prime \(Mt+a+d\) is \(\gg1/L\):
the modulus \(M\) is a fixed power of \(L\) in size, the class is odd,
and Siegel--Walfisz on the dyad applies, with the \(O(M)\) boundary
absorbed. Let \(Y\) count the prime pairs in \eqref{twoblocks}.
Independence gives
\(\E[Y\mid s]\gg_K J_s/(L\log M)\).

For distinct \(d,e\in\mathcal D_s\) the two-prime upper sieve in
each of the independent variables \(v,t\) gives a joint bound
\[
 \Pr(\text{both \(d,e\) succeed}\mid s)
 \ll_K (L\log M)^{-2}
          \prod_{\substack{\ell\mid d-e\\\ell>2}}(1+C_0/\ell)
\]
with absolute \(C_0\).
In each variable the two forms have no root at 2 and one or two
roots at odd \(\ell\) according as \(\ell\mid d-e\) or not.
The proof of Lemma~\ref{sieve} therefore applies on intervals of
lengths \(M/B\) and \(\asymp X/M\), whose logarithms are
\(\asymp_K\log M\) and \(\asymp L\), respectively.
Here \(|d-e|<B<M/B\).
In the \(v\) variable prime values below \((M/B)^{1/64}\) cost at
most \(O((M/B)^{1/64}+1)\) starting indices. For the diagonal use
the one-form sieve in each variable, giving \(O_K(1/(L\log M))\).

It remains to control the local factors after dividing by \(J_s^2\).
Take random odd \(s<B\) and, conditionally on \(s\), choose \(d,e\)
independently uniformly from \(\mathcal D_s\).
For odd \(1<h\le B\), put \(j=\lfloor\log_2 h\rfloor\).
Condition on \(s,e\) and the bits of \(d\) at positions \(\ge j\).
The possible lower parts of \(d\) lie in \([0,2^j)\) and are distinct
modulo \(h\). Thus the conditional probability of \(h\mid d-e\)
is at most \(2^{-b}\), where \(b\) counts the ones of \(s\) at
positions \(1,\ldots,j-1\). Averaging gives at most
\((3/4)^{j-1}\ll h^{-\delta_0}\), with
\(\delta_0=\log(4/3)/\log 2>0\).
When \(d\ne e\) all divisors in the product are at most \(B\).
Divisor expansion and the convergent product
\(\prod_{\ell>2}(1+C_0/\ell^{1+\delta_0})\) now bound the
average of that product, with \(d=e\) omitted, by a constant.

Choose \(\xi>0\) so small that \(D(1/2-\xi)>1\).
For all but \(o(1)\) of the odd \(s\) one has
\(J_s\ge B^{1/2-\xi}\), by the variance of a sum of independent
fair bits. By Markov's inequality a fixed positive fraction of
these \(s\) also have bounded conditional mean of the divisor
product on distinct \(d,e\).
For each of them \(\E[Y^2\mid s]\ll_K(J_s/(L\log M))^2\), with
the diagonal absorbed. Cauchy--Schwarz gives a positive conditional
probability of \(Y\ge\tfrac12\E[Y\mid s]\).
Taking any \(0<\gamma_C<D(1/2-\xi)-1\) proves the theorem.
\end{proof}

\section{A covering prime on each even row}

Write \(p\preceq s\) if every binary one of \(p\) is a one of \(s\).
Bourgain's low-degree Walsh estimate for primes gives an exceptional
set of integers \(p\) on each individual row. Here the vertex is
allowed to range up to the complementary summand.

\begin{theorem}\label{eachrow}
Fix \(0<\sigma<1/21\). Unconditionally there are constants
\(c_\sigma,c>0\) such that, on every sufficiently large even row \(N\),
all but \(O_\sigma(N\exp(-c_\sigma(\log N)^\sigma))\) odd integers
\(3\le p<N\) admit at least \(\exp(c(\log N)^{(1+\sigma)/2})\) different odd
primes \(a<N-p\) with \(p\preceq N-a\). Consequently every sufficiently
large even \(N\) has \(\gg N/(\log N)^2\) covered Chen representations:
\(N=p+q\), \(q\) an odd prime, \(p\ge3\) an odd integer with at most two
prime factors counted with multiplicity, and \(\binom{N-a}{p}\) odd
for some odd prime \(a<q\). The Chen threshold may be Siegel-ineffective.
\end{theorem}
This proves the asymptotic case of Melnyk's Question~6.
Melnyk asks for every even \(N\ge10\). Bourgain states his Walsh
bound for sufficiently many bits without a numerical cutoff.
The Walsh threshold is effective in principle. The bad-character
term in \cite[\S2, (2.10)--(2.13), (2.28)--(2.32)]{monotone}
includes a possible exceptional real character and is bounded by
Walsh cancellation and a zero-density estimate.
Together with the Chen threshold, this leaves a gap between the
asymptotic theorem and Melnyk's finite verification.
For his Question~7, on any sequence of rows carrying
\(\gg N/(\log N)^B\) ordered Goldbach pairs for some fixed \(B\),
the fraction having a covering prime tends to one, even with the
stated multiplicity. Any fixed lower cutoff on \(q\) removes at most
a fixed number of pairs. The classical almost-all Goldbach asymptotic
\cite[Chapter~3]{vaughan} gives such rows at density one.

\begin{proof}
Take the least \(M=2^k>N\), so \(N<M\le2N\). Identify residues modulo
\(M\) with their \(k\) binary digits. Write \(\lambda\) for uniform
probability on this cube and \(P_{\le d}\) for orthogonal projection
onto Walsh characters \(\chi_E(x)=\prod_{j\in E}(1-2x_j)\) of degree
\(|E|\le d\). Define \(h(x)=(\log x)\ind_{\PP}(x)-2\ind_{2\nmid x}\)
on \([0,M)\), with prime weight zero at 0 and 1.
For \(d_0<k^{4/7}(\log k)^{-2}\) and \(k\) sufficiently large,
Bourgain's Proposition~2, (2.4) \cite[p.~3 of the arXiv version]{monotone},
states
\[
 \sum_{\substack{|E|\le d_0\\ E\ne\varnothing,\{0\}}}
           |\widehat\Lambda(E)|^2 < \exp(-k^{3/7}).
\]
It follows that
\begin{equation}\label{walshinput}
              \|P_{\le d_0}h\|_{L^2(\lambda)}\ll \exp(-c_0 k^{1/3})
\end{equation}
for an absolute \(c_0>0\). Indeed the prime number theorem with its
classical error treats the constant and parity coefficients of \(h\):
the log-weighted odd primes have mean \(1+O(\exp(-c\sqrt{k}))\),
and the parity coefficient is its negative before centering. The \(L^2\) cost of removing proper prime
powers and 2 is \(O(k^2 M^{-1/4})\).

We first transfer \eqref{walshinput} uniformly to
\(h_N(s)=h((N-s)\bmod M)\). Put
\(d=\lceil k^{(1+\sigma)/2}\rceil\) and \(m=\lceil k^\sigma\rceil\).
The reflection \(T(s)=(N-s)\bmod M\) is the binary addition of the
fixed number \(N+1\) to the bitwise complement of \(s\), modulo \(M\).
For each output bit evaluate its incoming carry using only the preceding
\(m\) bits, starting with carry zero. When fewer bits precede it,
compute the carry exactly. This map \(T_m\) disagrees with \(T\)
on a set of measure at most \(k2^{-m}\): a disagreement requires all
\(m\) pairs of input bits to propagate the incoming carry. For uniform
input each such string has probability \(2^{-m}\).
The \(j\)-th output bit of \(T_m\) is the input bit \(s_j\) plus a
function of lower bits and a constant, modulo 2. Hence \(T_m\) is a
bijection by successive recovery of the input bits.

For a Walsh polynomial \(g\) of degree \(\le d\) and unit \(L^2\) norm,
\(g\circ T_m\) has unit norm and degree at most \(d(m+1)\), since one
output bit depends on at most \(m+1\) input bits. By involutivity of
\(T\), Cauchy--Schwarz on the disagreement set and the two bijections,
\[
 |\langle h_N,g\rangle|
 \le \|P_{\le d(m+1)}h\|_2+2\|h\|_\infty(k2^{-m})^{1/2}.
\]
Since \(1/2+3\sigma/2<4/7\), we have
\(d(m+1)<k^{4/7}(\log k)^{-2}\) eventually. Taking the supremum
and using \(\|h\|_\infty\ll k\) gives
\(\|P_{\le d}h_N\|_2\le\exp(-k^\sigma/5)\) for large \(k\).
Here \((\log 2)/2>1/5\) in the carry bound and \(\sigma<1/3\)
in \eqref{walshinput}.

Let \(b=\lceil k^\sigma\rceil\), for \(k\) sufficiently large.
Call the top \(b\) bits and bit zero inactive, and let \(I\) be the
set of remaining, active positions. Draw \(S\) uniformly from the whole
cube. Copy its inactive bits unchanged to \(P\), so they remain independent
fair bits. At each active position copy a zero, and independently retain
a one in \(P\) with probability \(1-t\), where
\(t=\eta k^{-(1-\sigma)/2}\) and \(\eta=1/100\).
Then \(P\preceq S\). In the law \(\nu\) of \(P\) the active bits
are independent with one probability \((1-t)/2\). Write
\(Kf(P)=\E[f(S)\mid P]\). For a single active position the conditional
mean of its uniform centered sign is its centered, unit-variance
sign under \(\nu\), multiplied by
\(\rho=\sqrt{(1-t)/(1+t)}\). This follows either from the two possible
outputs or from the covariance \((1-t)/4\) of the two bits.
Independence and orthogonality of products of the centered signs give
\[
 \|Kh_N\|_{L^2(\nu)}^2
   =\sum_E \rho^{2|E\cap I|}\,|\widehat h_N(E)|^2
   \le\|P_{\le d}h_N\|_2^2+
           \rho^{2(d-b-1)}\|h_N\|_2^2 .
\]
Since \(d-b-1\ge d/2\) eventually and \(\log\rho^2\le-2t\),
the last term is \(O(k^2\exp(-\eta k^\sigma))\).
Thus \(\|Kh_N\|_{L^2(\nu)}^2\le\exp(-\eta k^\sigma/2)\)
for large \(k\). The uniform law on lower words satisfies
\[
 \E_\nu[(d\lambda/d\nu)^2]=(1-t^2)^{-|I|}
                        \le\exp(2\eta^2 k^\sigma).
\]
Cauchy--Schwarz consequently bounds the uniform probability of
\(|Kh_N|\ge1\) by \(\exp(- (\eta/4-\eta^2)k^\sigma)\),
with positive exponent coefficient.

For all but \(O_\sigma(M\exp(-c_\sigma k^\sigma))\) odd words \(p\), the conditional mean at
\(P=p\) of the log-prime weight of \((N-S)\bmod M\) exceeds one.
Indeed parity is fixed, \(N\) is even, and the centered conditional
mean just estimated is \(Kh_N(p)\). For an absolute \(c_1>0\), apart from \(O(Me^{-c_1 k})\)
words, at least \(k/4\) active bits of \(p\) are zero, by the binomial
tail under the uniform law. At each such zero bit the probability
that \(S\) is also zero is \(1/(1+t)\), independently conditional on
\(P=p\). The contribution of \(S=p\) to the prime mean is therefore
\(O(k(1+t)^{-k/4})=o(1)\).
In fact every conditional atom has probability at most
\((1+t)^{-k/4}\), since changing a zero has probability \(t/(1+t)\).
Each strict superword contributes at most \(O(k(1+t)^{-k/4})\) to
the mean, so at least \(\exp(c k^{(1+\sigma)/2})\) of them have a prime
\((N-s)\bmod M\), for some absolute \(c>0\).
The frozen top bits give \(0<s-p<M/2^b\). Discarding the at most
\(M/2^b+1\) values with \(0<N-p\le M/2^b\) ensures \(s<N\).
Thus \(a=N-s\) is an actual odd prime strictly below \(N-p\).

Finally Chen's quantitative theorem \cite{chenoriginal}, in the form of
Halberstam \cite[pp.~281--283, $a=-1$, $h=x=N$]{chenrow},
gives \(\gg N/(\log N)^2\) distinct \(p=N-q\) with \(q\) prime
and \(p\) a product of at most two primes counted with multiplicity.
Exceptional endpoints and parity cost \(O(1)\).
The stretched exponential saves more than any fixed power of
\(\log N\). Apply the first assertion and use Lucas' criterion.
\end{proof}

\paragraph{A vertex bound on a row with many small summands.}
The cyclic estimate before the last boundary deletion is uniform in
\emph{every} even shift \(b_0\bmod M\). In particular take \(M\) as
the least power of two above \(H\), \(b_0=N\bmod M\), and suppose
\(2H<N-H\). Except for \(O_\sigma(H\exp(-c_\sigma(\log H)^\sigma))\)
odd \(p\le H\), there are at least \(\exp(c(\log H)^{(1+\sigma)/2})\) distinct
odd primes \(a<M\) with \(p\preceq s\), where
\(s=(b_0-a)\bmod M\) denotes the least nonnegative residue.
Indeed the proof of Theorem~\ref{eachrow} establishes precisely the
cyclic estimate, with \(b_0\) in place of \(N\), before requiring
\(s<N\). Now \(q=N-p>a\), and the low bits of \(q-a\) represent
\(s-p\), disjoint from \(p\). The high bits do not meet \(p<M\).
Thus on any individual row the same absolute error bounds the number
of small Goldbach summands lacking that many vertices \(a\le2H\).

At \(H=\lfloor X^\theta\rfloor\), \(0<\theta<1\), this error is
\(o(P/\log X)\), where \(P=\#\{p\in\PP:p\le H\}\) as in
Section~1. Proposition~\ref{quant} therefore gives the
power-saving exceptional bound for \(a_*(N)\le N^\kappa\) under
Dirichlet GRH for every fixed \(\kappa>0\), and under the stated
\({\rm QRH}(7/8)\) for every fixed \(\kappa>1/6\). In each case choose
an admissible \(\theta<\min(\kappa,1)\).
The unconditional version for \(\kappa>1/15\) recovers the logarithmic
exceptional bound of Theorem~\ref{cover}. The averaged classical
argument of Lemma~\ref{binary} also applies at the critical length,
where the rowwise absolute error alone would be too large.


\begin{thebibliography}{99}\small
\bibitem{prachar} K. Prachar, \emph{\"Uber Zahlen, die sich als Summe
einer Primzahl und einer \textquotedblleft kleinen\textquotedblright\
Potenz darstellen lassen. II}, Monatsh. Math. \textbf{69} (1965), 62--68,
\href{https://doi.org/10.1007/BF01313444}{doi:10.1007/BF01313444}.
\bibitem{wz} D. Wolke and T. Zhan, \emph{Some remarks on the binary
Goldbach problem}, Arch. Math. \textbf{61} (1993), 241--249,
\href{https://doi.org/10.1007/BF01198720}{doi:10.1007/BF01198720}.
\bibitem{duf} G. Dufner, \emph{Bin\"ares Goldbachproblem mit
Einschr\"ankung an die Summanden}, Period. Math. Hungar. \textbf{30}
(1995), 105--134, \href{https://doi.org/10.1007/BF01876626}{doi:10.1007/BF01876626}.
\bibitem{dw} G. Dufner and D. Wolke, \emph{Einige Bemerkungen zum
Goldbach'schen Problem}, Monatsh. Math. \textbf{118} (1994), 75--82,
\href{https://doi.org/10.1007/BF01305775}{doi:10.1007/BF01305775}.
\bibitem{gran} A. Granville, J. van de Lune and H. J. J. te Riele,
\emph{Checking the Goldbach conjecture on a vector computer}, in
\emph{Number Theory and Applications}, ed. R. A. Mollin, Kluwer, 1989,
423--433, \href{https://ir.cwi.nl/pub/1570/1570D.pdf}{authors' paper}.
\bibitem{ohp} T. Oliveira e Silva, S. Herzog and S. Pardi,
\emph{Empirical verification of the even Goldbach conjecture and
computation of prime gaps up to \(4\cdot10^{18}\)}, Math. Comp.
\textbf{83} (2014), 2033--2060,
\href{https://doi.org/10.1090/S0025-5718-2013-02787-1}{doi:10.1090/S0025-5718-2013-02787-1}.
\bibitem{gallagher} P. X. Gallagher, \emph{On the distribution
of primes in short intervals}, Mathematika \textbf{23} (1976), 4--9,
\href{https://doi.org/10.1112/S0025579300016442}{doi:10.1112/S0025579300016442}.
Corrigendum, ibid. \textbf{28} (1981), 86.
\bibitem{kow} E. Kowalski, \emph{Averages of Euler products, distribution
of singular series and the ubiquity of Poisson distribution}, Acta Arith.
\textbf{148} (2011), 153--187, \href{https://doi.org/10.4064/aa148-2-4}{doi:10.4064/aa148-2-4}.
\bibitem{vaughan} R. C. Vaughan, \emph{The Hardy--Littlewood Method},
2nd ed., Cambridge Tracts in Mathematics 125, Cambridge, 1997,
\href{https://doi.org/10.1017/CBO9780511470929}{doi:10.1017/CBO9780511470929}.
\bibitem{primes} D. Koukoulopoulos, \emph{The Distribution of Prime
Numbers}, Graduate Studies in Mathematics 203, American Mathematical Society,
2019, \href{https://dms.umontreal.ca/~koukoulo/documents/publications/primes.pdf}{author's edition}.
\bibitem{short} D. Koukoulopoulos, \emph{Primes in short arithmetic
progressions}, Int. J. Number Theory \textbf{11} (2015), 1499--1521,
\href{https://doi.org/10.1142/S1793042115400035}{doi:10.1142/S1793042115400035}.
\bibitem{gmp} L. Greni\'e, G. Molteni and A. Perelli, \emph{Primes
and prime ideals in short intervals}, Mathematika \textbf{63} (2017),
364--371, \href{https://doi.org/10.1112/S0025579316000310}{doi:10.1112/S0025579316000310}.
\bibitem{jb} Z. Juh\'asz and M. Bartalos, \emph{Predicting the size
ranking of minimal primes in the generalised Goldbach partitions},
2025, \href{https://arxiv.org/abs/2510.21870}{arXiv:2510.21870}.
\bibitem{mrt} K. Matom\"aki, M. Radziwi\l{}\l{} and T. Tao,
\emph{Correlations of the von Mangoldt and higher divisor functions I.
Long shift ranges}, Proc. Lond. Math. Soc. (3) \textbf{118} (2019),
284--350, \href{https://doi.org/10.1112/plms.12181}{doi:10.1112/plms.12181}.
\bibitem{mel} M. Melnyk, \emph{Goldbach partitions and the Sierpi\'nski
triangle}, preprint dated 28 November 2026, version 1,
\href{https://doi.org/10.5281/zenodo.24638381}{doi:10.5281/zenodo.24638381}.
\bibitem{chang} M.-C. Chang, \emph{Short character sums for composite
moduli}, J. Anal. Math. \textbf{123} (2014), 1--33,
\href{https://doi.org/10.1007/s11854-014-0012-y}{doi:10.1007/s11854-014-0012-y}.
Equation numbering of \href{https://arxiv.org/abs/1201.0299v2}{arXiv:1201.0299v2}.
\bibitem{bourg} J. Bourgain, \emph{Prescribing the binary digits of primes,
II}, Israel J. Math. \textbf{206} (2015), 165--182,
\href{https://doi.org/10.1007/s11856-014-1129-5}{doi:10.1007/s11856-014-1129-5}.
\bibitem{may} J. Maynard, \emph{Primes with restricted digits},
Invent. Math. \textbf{217} (2019), 127--218,
\href{https://doi.org/10.1007/s00222-019-00865-6}{doi:10.1007/s00222-019-00865-6}.
\bibitem{monotone} J. Bourgain, \emph{Monotone Boolean functions capture
their primes}, J. Anal. Math. \textbf{124} (2014), 297--307,
\href{https://doi.org/10.1007/s11854-014-0033-6}{doi:10.1007/s11854-014-0033-6}.
See also \href{https://arxiv.org/abs/1211.6760v1}{arXiv:1211.6760v1},
\S2, p.~3, whose equation numbering is used here.
\bibitem{chenoriginal} J.-R. Chen, \emph{On the representation of a larger
even integer as the sum of a prime and the product of at most two primes},
Sci. Sinica \textbf{16} (1973), 157--176.
\bibitem{chenrow} H. Halberstam, \emph{A proof of Chen's theorem},
Ast\'erisque \textbf{24--25} (1975), 281--293,
\href{https://www.numdam.org/item/AST_1975__24-25__281_0/}{Numdam}.
\bibitem{dav} H. Davenport, \emph{Multiplicative Number Theory}, 3rd ed.,
revised by H. L. Montgomery, Graduate Texts in Mathematics 74, Springer,
2000, \href{https://link.springer.com/book/9780387950976}{ISBN 978-0-387-95097-6}.
\bibitem{alp} L. Alp\"oge, announcement concerning the Riemann hypothesis
and the generalised Riemann hypothesis, November 2026,
\href{https://alpo.ge/remark.pdf}{author's note}.
\bibitem{lin} K. Lin, \emph{Asymmetric binary Goldbach with a
logarithmically small prime}, preprint, 29 November 2026,
\href{https://doi.org/10.5281/zenodo.24652278}{doi:10.5281/zenodo.24652278}.
\bibitem{shi} W. Shi, \emph{A matrix-theoretic exact formula for counting
primes in intervals between consecutive odd squares},
\href{https://arxiv.org/abs/2605.21529v6}{arXiv:2605.21529v6}, 2026.
The title printed on the v6 PDF is \emph{Matrix B: exact prime counting,
algebraic row correspondences, and semiprime distributions}.
\bibitem{shaik} I. A. Shaik, \emph{Goldbach representations with a summand
at most \(X^{0.37+\eps}\) for almost all even integers in
\((X,X+X^{3/4}]\)}, preprint, version 1.1, 2 December 2026,
\href{https://doi.org/10.5281/zenodo.24746794}{doi:10.5281/zenodo.24746794}.
Version 1.0, 30 November 2026,
\href{https://doi.org/10.5281/zenodo.24682554}{doi:10.5281/zenodo.24682554}.
\bibitem{kc} C. Karalis and R. Cleveland, \emph{Two-sided deviations in
Goldbach's formula on arithmetic progressions under GRH}, preprint,
version 5, 7 December 2026,
\href{https://doi.org/10.5281/zenodo.24943007}{doi:10.5281/zenodo.24943007}.
Propositions 3T to 3W were added in version 4, 7 December 2026,
\href{https://doi.org/10.5281/zenodo.24920917}{doi:10.5281/zenodo.24920917},
and Propositions 3X and 3Y in version 5.
\end{thebibliography}
\end{document}